\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\intt}{\operatorname{int}}

\newcommand{\ext}{\operatorname{ext}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}

\newcommand{\face}{\operatorname{face}}
\newcommand{\lin}{\operatorname{span}}

\newcommand{\DE}{\mathsf D}
\newcommand{\Steer}{\mathsf S}
\newcommand{\Q}{\mathcal Q}
\newcommand{\EE}{\widehat E}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\tpose}{\mathsf T}
\newcommand{\cl}{\mathrm{cl}}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={How Many Steering Outcomes Determine All Quantum Instruments?},pdfsubject={A sharp label threshold for quantum reconstruction on finite registers},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries How Many Steering Outcomes Determine\\[.15em] All Quantum Instruments?}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
How many equally probable steering outcomes suffice to determine all finite quantum instruments? Consider finite-dimensional causal operational theories with local equivalence of channels and a dense set of purifiable states on each system. Suppose the real span of the states of each elementary wire has dimension at most $D^2$. Then exact steering of every equiprobable $D^2$-term decomposition from every pure bipartite source is equivalent to complex quantum geometry with every finite instrument physically available. This uniform count is sharp for every integer $D\ge2$, independently of register length. Binary steering already fixes the geometry. For the remaining step we construct destructive readouts on encoded qubits and route the quantum output conditionally. With $2\le k<D^2$ labels a cyclic shift can remain at half diamond distance at least $1-k/D^2$ from every physical channel. We also construct theories in which a selected purification of each full-rank state passes steering tests of every length, yet the identity is the only physical unitary channel on an elementary wire.
\end{abstract}


\section{Introduction}

Two laboratories share a pure state. One measures its share and reports a label to prepare a prescribed ensemble in the other. A requirement with two equally probable labels looks modest. In the setting studied here it already determines the geometry of all state spaces. It leaves open whether a laboratory can return even one qubit in the state prescribed by a chosen unitary.

Our question is how much larger the alphabet must be to settle the second issue. For registers generated by qubits the sharp answer is four. Three labels can fail even when all three-term ensembles can be produced with their exact probabilities. For registers of indivisible $d$-level wires the corresponding guarantee is $d^2$. In particular, two qubits and one elementary four-level wire have the same Hilbert-space dimension but can have different steering requirements. The distinction is whether the two factors can be addressed as separate wires.

\paragraph{Steering and reconstruction.}
The ensemble theorem of Hughston, Jozsa and Wootters \cite{hjw14}, followed by coarse-graining, supplies steering in complex quantum theory. Barnum et al.\ \cite[Appendix B, Definition~9]{entropy} already require every pure bipartite source to steer decompositions into distinct pure states of arbitrary length. Here we fix the number of terms and their weights, allowing mixed and repeated terms.

Barnum, Gaebler and Wilce \cite{bgw} study homogeneity when each state admits some steering source. The corrected argument in \cite[Theorem~51 and Appendix~A.1]{buw} uses a fixed steering system of the same vector-space dimension as the steered system. \par Surace \cite[Supplement S3, Theorem~2]{surace} uses a source on two copies with identical interior marginals and steering in both directions. Our condition applies to every available pure source. Its auxiliary can vary in type and dimension, and some marginals may initially have no purification.

Purification with reversible uniqueness has strong operational consequences \cite{cdp,nakahira}. With exact existence, ordinary channel conversion of purifications also suffices for reconstruction \cite{qr1}. With only dense existence, transitivity on pure states gives a route to quantum geometry \cite{qr3}, whereas exact conversion on coincident marginals can leave nonquantum examples \cite{qr4}. We assume neither transitivity nor a conversion rule. Our key step lifts a binary split through an extreme effect while preserving the entire unconditioned marginal. A maximum on a fixed compact set then gives a joint state with a prescribed extension. The distinction between access to ensembles and physical generation of extensions \cite[Propositions~10--11]{complete} matters here. Existence of that joint state alone supplies no deterministic physical transformation.

\paragraph{Counting measurement outcomes.}
Filippov, Heinosaari and Lepp\"aj\"arvi \cite[Definition~4 and discussion following it]{fhl} identify $d^2$ as the maximal effective number of outcomes for a quantum system of dimension $d$ under mixing and classical postprocessing. Here the dimension bound applies to each generating wire. A joint register may be arbitrarily large, and the allowed simulations include auxiliary states, adaptive measurements and routing. Binary measurement trees \cite{ao} use quantum systems retained after intermediate tests. The steering assumption specifies only classical outputs. In particular it supplies no instrument for keeping the measured input after either outcome.

\paragraph{From readouts to outputs.}
We use gate teleportation \cite{gottesman13} and the tracking of known Pauli factors in measurement-based computation \cite{cln}. For a final classical readout these factors can be removed by relabelling. Returning an unknown quantum state requires a further step. We apply the two-measurement theorem of \cite[Theorem~1]{qr5} only after obtaining every finite destructive measurement. On the converse side, the entanglement fidelity bound for teleportation with a short message \cite[Lemma~1]{cl} applies at the first destructive use of an input. A circuit can also route the input without measuring it. We choose a target for which this second possibility provides no advantage.

\section{Operational setting and results}\label{sec:main}

\subsection{Systems and physical tests}
We work in the finite-dimensional causal operational framework of \cite{nakahira,qr1}. Each system $A$ has a real vector space $V_A$, a closed pointed generating state cone $C_A$, and a unique deterministic effect $u_A$, strictly positive on nonzero states. Write
\[
 \Omega_A=\{x\in C_A:u_A(x)=1\},\qquad P_A=\ext\Omega_A .
\]
The nonempty compact base $\Omega_A$ consists of the actual normalized preparations. Its extreme points are pure. Its relative interior consists of the internal states. The order $x\le y$ means $y-x\in C_A$. We use subscripts for marginals, so $\psi_X$ is obtained from $\psi_{XB}$ by discarding $B$. A purification of $\rho$ is a pure state with marginal $\rho$ on the specified system.

The systems include a trivial wire and all finite composites of the given types, with reversible reassociation and exchange, and $u_{AB}=u_A\otimes u_B$. Circuits admit finite sequential and parallel composition, finite classical randomization with arbitrary probabilities, coarse-graining, discarding and classical control of later tests. A record can select the output wire. Channels are deterministic. Postselecting success does not supply a channel. A physical instrument is a jointly realizable list of events summing to a channel. Separate realizability of the events with the correct sum does not suffice. A measurement has trivial output. States and effects separate one another. Some system has two perfectly distinguishable states.

Two conditions will be in force in the reconstruction argument, including on composites.
\begin{description}
\item[$\LT$] If two channels have identical probabilities on every isolated input and output test, they are equal in every circuit, including with a reference.
\item[$\DE$] For each $X$, the marginals $\psi_X$ of pure $\psi_{XB}$, with $B$ allowed to vary, are dense in $\Omega_X$.
\end{description}
There is no bound on the auxiliary size in $\DE$. The purifiable states may initially omit boundary points. No set of physical measurements, gates or instruments is assumed closed.

\paragraph{Linear coordinates.}
By \cite[Lemmas~2--3]{qr1}, $\LT$ gives $V_{AB}=V_A\otimes V_B$ with the usual action on tensor factors. Briefly, choose a normalized basis $\rho_i$ with dual rows $b_i$. On isolated inputs the identity is $\rho_1u_A+\sum_{i>1}(\rho_i-\rho_1)b_i$. Each $b_i$ is a real combination of binary effects. For a physical binary effect $f$, $(\rho_i-\rho_1)f$ is the difference of two measure-and-prepare channels. Moving negative terms to the other side and normalizing gives an equality of mixtures of channels. By $\LT$ it holds on extensions. Applying it to one side of any joint state proves product spanning, and product effects separate the resulting coefficients. If one marginal is pure, each conditional on that side is proportional to it, hence the joint state is a product. This also proves purity of products of pure states.

\paragraph{Independent elementary wires.}
A generating list $\mathcal A$ specifies the available factorizations. Every register is a finite product of its members, up to reassociation and exchange. A generator may itself have composite matrix size. An abstract factorization of that integer does not give access to separate physical wires. Classical labels are control data and need not belong to $\mathcal A$.

\subsection{The steering test}

For $\psi\in P_{XB}$ an ensemble of its retained marginal is a finite list $x_i\in C_X$ with $\sum_i x_i=\psi_X$. Its weights are $u_X(x_i)$. We write $\Steer_k$ for the following condition.
\begin{quote}
For every pure $\psi_{XB}$ and every decomposition of $\psi_X$ into $k$ substates of mass $1/k$, one physical measurement $(b_i)_{i=1}^k$ on $B$ satisfies
\begin{equation}\label{eq:steer}
             (\id_X\otimes b_i)\psi=x_i \quad (1\le i\le k).
\end{equation}
\end{quote}
The substates need not be pure or distinct. Both $X$ and $B$ may be large registers. The measurement may depend on the source and on the ensemble.

The \emph{operational closure} of an instrument set is the closure at fixed input, output and ordered outcome list, in the finite-dimensional space of lists of linear maps. All branches converge together, with their original weights. In $\Steer_k^{\cl}$ we permit a measurement in this closure. Equivalently one may approximate all the target substates simultaneously to arbitrary accuracy, since the effect interval in the mathematical dual cone is compact.

By \emph{quantum geometry} we mean a simultaneous choice of coordinates identifying each state cone with the cone of positive semidefinite complex Hermitian matrices, its unit with trace, and the composites with the ordinary complex tensor products up to unitary identifications. The available systems need not include every matrix size. In such coordinates a finite quantum instrument is a list of completely positive maps with trace-preserving sum. Every physical event is completely positive by testing it on one side of a maximally entangled state of its input and a copy \cite{choi}.

\begin{theorem}[Sharp label threshold]\label{th:main}
Assume $\LT$ and $\DE$. Let $k\ge2$ be an integer and let the generating list satisfy
\begin{equation}\label{eq:bound}
                      \dim_{\R} V_A\le k \qquad(A\in\mathcal A).
\end{equation}
Then $\Steer_k$ holds if and only if there is quantum geometry and every finite quantum instrument is physical. The equivalence also holds with $\Steer_k^{\cl}$ and all finite quantum instruments in operational closure.

For each integer $D\ge2$, let $k_{\min}(D)$ be the least label count guaranteeing the physical conclusion throughout the class $\dim_{\R}V_A\le D^2$ for every generator. For both exact and closure guarantees,
\begin{equation}\label{eq:threshold}
                         \boxed{k_{\min}(D)=D^2.}
\end{equation}
\end{theorem}

\noindent\textbf{Sharpness.} For each $d\ge2$ and $2\le k<d^2$ there is a theory on one elementary $d$-level wire with all quantum states, exact purification and exact steering of every ensemble with at most $k$ terms. Yet for the cyclic shift channel $\mathcal U$ on this wire,
\begin{equation}\label{eq:gap}
 \inf_{\Lambda\ \mathrm{a\ physical\ channel}}\ \frac12\|\mathcal U-\Lambda\|_\diamond
                      \ \ge\ 1-\frac{k}{d^2}.
\end{equation}

For matrix size $d_A$ we have $\dim_{\R}V_A=d_A^2$. The threshold counts outcomes per steering test. It bounds neither the number of sources and ensembles tested nor the total circuit records. At $k=d^2-1$, \eqref{eq:gap} gives $1/4$ for qubits and $1/9$ for qutrits.

\begin{theorem}[Binary steering and geometry]\label{th:binary}
Under $\LT$ and $\DE$, $\Steer_2^{\cl}$ implies quantum geometry and the availability of every binary quantum measurement in operational closure. With $\Steer_2$ every binary quantum measurement is physical.
\end{theorem}

Sections~\ref{sec:lift} and~\ref{sec:geo} prove Theorem~\ref{th:binary} without a bound on the generators. Section~\ref{sec:circuit} uses the bound to obtain exact measurements of arbitrary size and then instruments. Section~\ref{sec:lower} proves sharpness. Section~\ref{sec:selected} explains why even exact steering with every number of outcomes can be insufficient if the source quantifier is weakened.

\section{From equal weights to a prescribed extension}\label{sec:lift}

\subsection{Changing the probabilities without adding outcomes}

\begin{lemma}[Balancing]\label{lem:balance}
Under $\LT$ and $\DE$, $\Steer_k$ implies exact steering of every ensemble with at most $k$ members from every pure source. The same implication holds in operational closure.
\end{lemma}
\begin{proof}
Let $a$ be a physical binary effect on $Z$ that distinguishes a pair of states, with $a(z)=0$ on one of them. Fix $0<\delta<1/k$. As $\tau$ varies over internal states, $(1-\delta)z+\delta\tau$ ranges over a nonempty relatively open set. By $\DE$ there is a pure $\Gamma_{ZF}$ with such a marginal $\sigma$. Put $y=\delta\tau$. Then $a(y)=a(\sigma)>0$ and $\sigma-y\ge0$.

Pad the desired ensemble of $\rho=\psi_X$ with zeros to obtain $x_1,\ldots,x_k$. For $t_i=u_X(x_i)$ set
\begin{equation}\label{eq:pad}
 h_i=\frac{1/k-\delta t_i}{1-\delta},\qquad
 v_i=x_i\otimes y+h_i\rho\otimes(\sigma-y).
\end{equation}
The $h_i$ form a probability distribution, the $v_i$ have mass $1/k$, and their sum is $\rho\otimes\sigma$. Steer this ensemble on the pure product $\psi\otimes\Gamma$ by a measurement on $BF$. Supply the same normalized state
\[
                  \omega_F=(a\otimes\id_F)\Gamma/a(\sigma)
\]
to its $F$ input at every use. The resulting measurement on $B$ gives $x_i$, since $(\id_X\otimes a)v_i=a(\sigma)x_i$. The state $\omega_F$ is an available preparation. No outcome of the steering measurement has been postselected. Merge the padded labels into any genuine outcome. Substitution and merging preserve operational closure.
\end{proof}

\subsection{Correlation maps and their faces}

For the rest of this section and Section~\ref{sec:geo}, assume $\LT,\DE$ and $\Steer_2^{\cl}$. We can now use all binary decompositions in closure. Let $\EE_A$ be the closed cone generated by the physical binary effects. Let $\Q(A,B)$ be the closed cone generated by physical events from $A$ to $B$. These cones allow arbitrary nonnegative scaling. They are stable under the relevant circuit compositions by linearity and passage to limits. In particular a contraction by $d\in\EE_P$ on one factor, written $d\xi$, produces a positive vector on the others. The unit $u_P$ is interior to $\EE_P$, since a spanning list of binary effects and their complements sum to a multiple of $u_P$. We have not assumed $\EE_P=C_P^*$.

Write $\face_C(x)=\{y\in C:y\le t x\text{ for some }t>0\}$ for the minimal face of $x$. It is closed, since a face of a closed cone in finite dimensions is its intersection with the linear span of the face. The face argument goes back to \cite[Lemma~5.2]{bgw} and \cite[Lemma~64]{buw}. Probabilistic teleportation under purification gives a scaled right inverse from a single internal marginal \cite[Corollary~19]{cdp}. We derive the right inverse in the closed rescaled effect cone using only binary steering, adapting \cite[Lemmas~4 and~28]{qr1}.

\begin{lemma}[Faces and a joint right inverse]\label{lem:face}
For a pure state $\Xi_{AS}$ with marginals $\rho,\beta$ let $L:V_S^*\to V_A$ be $Lb=b\Xi$. Then
\begin{equation}\label{eq:faces}
 L(\EE_S)=\face_{C_A}(\rho),\qquad
 L^*(\EE_A)=\face_{C_S}(\beta).
\end{equation}
If $\rho$ is internal, $L$ is onto and $L^*$ identifies $\EE_A$ order-isomorphically with the second face. Under the same internality assumption there exists $M\in\EE_{SA}$ such that
\begin{equation}\label{eq:right}
       [M(x)](y)=M(y\otimes x),\qquad LM=\id_A
       \quad(x\in V_A,\ y\in V_S).
\end{equation}
\end{lemma}
\begin{proof}
Every physical conditional lies between zero and its marginal. Scaling and closure preserve membership in the corresponding face. Conversely every $0\le x\le\rho$ occurs by binary steering in closure. Scaling and interchanging the two systems proves \eqref{eq:faces}. An internal $\rho$ has full face, giving surjectivity and hence injectivity of $L^*$.

We need a uniform variant of product domination \cite[Theorem~3]{cdp}. If $\alpha$ is internal on $A$, there is a finite $t\ge1$, independent of $Y$, with
\begin{equation}\label{eq:dom}
               \zeta_{YA}\le t\,\zeta_Y\otimes\alpha
               \quad(\zeta\in C_{YA}).
\end{equation}
Indeed choose a physical binary effect basis on $A$ with dual vectors $v_j$. Then $\zeta=\sum_j y_j\otimes v_j$, where $0\le y_j\le\zeta_Y$. Choose $t_j>0$ with $v_j\le t_j\alpha$. The difference $t_j\zeta_Y\otimes\alpha-y_j\otimes v_j$ is the sum of $t_j(\zeta_Y-y_j)\otimes\alpha$ and $y_j\otimes(t_j\alpha-v_j)$. Summing proves the claim even though the $v_j$ may have negative components.

Apply \eqref{eq:dom} to $\Xi$ with $\alpha=\rho$ and the factors exchanged. In $\Xi_{12}\otimes\Xi_{34}$ on $A_1S_2A_3S_4$, the marginal on $14$ is $\rho\otimes\beta$ and its face contains $\Xi_{14}$. By \eqref{eq:faces} a joint row $M$ on $23$ produces $\Xi_{14}$. Contracting also with an arbitrary row on system $4$ gives $LML=L$. Since $L$ is onto, $LM=\id_A$.
\end{proof}

\subsection{Lifting through an extreme effect}

The next result keeps the unconditioned state exactly fixed. This equality is what allows a two-outcome steering assumption to control an extension with an arbitrary output system.

\begin{lemma}[Marginal-preserving lift]\label{lem:lift}
Let $d$ generate an extreme ray of $\EE_P$, let $\xi\in C_{PY}$, and let $\zeta\in C_{YA}$ satisfy $\zeta_Y=d\xi$. Then some $W\in C_{PYA}$ satisfies
\begin{equation}\label{eq:lift}
                    W_{PY}=\xi,\qquad dW=\zeta .
\end{equation}
\end{lemma}
\begin{proof}
\emph{Lifting a split.}
We first show that whenever $d\xi=y_0+y_1$ with $y_i\in C_Y$, there exist $U_i\in C_{PY}$ such that
\begin{equation}\label{eq:split}
                U_0+U_1=\xi,\qquad dU_i=y_i .
\end{equation}
The case $d\xi=0$ is immediate. Otherwise normalize $\xi$, scaling the two targets by the same factor. For $\epsilon_j\downarrow0$ in $(0,1)$ choose pure states $\Theta_j$ on $PYF_j$ such that
\[
        (\Theta_j)_{PY}=(1-\epsilon_j)\xi+\epsilon_j\chi_j
\]
with $\chi_j$ internal. These choices exist by density in relatively open sets. The $P$ marginal is internal, since marginalization maps the relative interior onto the relative interior. By Lemma~\ref{lem:face} for the cut $P\mid YF_j$, the vector $d\Theta_j$ generates an extreme ray of the opposite face and hence of $C_{YF_j}$.

The mass $d((\Theta_j)_P)$ is positive by internality. Thus the normalized conditional is an actual pure preparation by the assumption on the base, even if $d$ is only a limit of rescaled effects. Its $Y$ marginal before normalization has the binary split
\[
           (1-\epsilon_j)y_0,\qquad
           (1-\epsilon_j)y_1+\epsilon_j d\chi_j .
\]
Divide by the mass of $d\Theta_j$ and apply binary steering in closure. Apply the resulting two effects on $F_j$ to the original $\Theta_j$. They sum to the unit, so the two positive vectors obtained on $PY$ sum to $(\Theta_j)_{PY}$. Contracting by $d$ yields the displayed pair. Both vectors have bounded mass on the fixed system $PY$. A common subsequential limit, followed by restoration of the scale, proves \eqref{eq:split}.

\emph{Completing the extension.}
Fix an internal $\alpha$ on $A$. Maximize $s\in[0,1]$ subject to
\[
     W\in C_{PYA},\qquad W_{PY}\le\xi,\qquad dW=s\zeta .
\]
The zero choice is feasible. The feasible set is compact by the mass bound. At a maximizer put $R=\xi-W_{PY}$. If $s<1$, then \eqref{eq:dom} gives
\[
 d(R\otimes\alpha)=(1-s)\zeta_Y\otimes\alpha
                         \ \ge\ \frac{1-s}{t}\zeta .
\]
Apply \eqref{eq:split} with $YA$ in place of $Y$. One piece $U\le R\otimes\alpha$ has $dU=(1-s)\zeta/t$. Thus $W+U$ is feasible at $s+(1-s)/t>s$, a contradiction. At $s=1$ we have $dR=0$. Adding $R\otimes\alpha$ to $W$ gives both equalities in \eqref{eq:lift}.
\end{proof}

The maximization concerns positive vectors on a fixed composite. It does not take a limit of protocols and declare the limiting protocol physical. In particular, the step from an extreme effect to a pure conditional used only the two face identities.

\section{Why binary steering determines the geometry}\label{sec:geo}

The generator we seek is the one in \cite[Lemma~51]{nakahira} and \cite[Proposition~14]{qr1}. We obtain it by varying the conditioning effect in Lemma~\ref{lem:lift}. The resulting one-parameter groups lie in the closed cone of rescaled operations.

\subsection{Excluding a polyhedral obstruction}

\begin{proposition}\label{prop:infinite}
Some fixed system has a closed effect cone with infinitely many extreme rays.
\end{proposition}
\begin{proof}
Fix a system $P$ and a generator $d$ of an extreme ray of $\EE_P$. For $h\in\intt\EE_P$ consider
\begin{equation}\label{eq:min}
        m(h)=\min\{h(c):c\in C_P,\ d(c)=1\}.
\end{equation}
The slice is nonempty. Since $h$ dominates a positive multiple of $u_P$, the minimum is attained and positive.

\emph{Uniqueness.}
Choose a system $A$ with a binary measurement $a_0,a_1$ distinguishing $x_0,x_1$ perfectly. By $\DE$ choose a pure $\Xi_{AS}$ with internal $A$ marginal, and use $L,M,\beta$ from Lemma~\ref{lem:face}. Write $\beta_i=a_i\Xi$. These vectors are independent because $L^*$ is injective, and $\beta_0+\beta_1=\beta$.

If $c_0,c_1$ minimize \eqref{eq:min}, set $\xi=c_0\otimes\beta_0+c_1\otimes\beta_1$. Then $d\xi=\beta$. By Lemma~\ref{lem:lift} there is a positive $W$ on $PSA$ with $W_{PS}=\xi$ and $dW=\Xi$, exchanging factors as needed. Put $m=m(h)$. The row $h-md$ is nonnegative on $C_P$ by minimization and vanishes on $W_P$. For every physical binary effect $b$ on $SA$, it therefore vanishes on $bW$, which lies between zero and $W_P$. Separation gives
\[
                           hW=m\Xi .
\]
This use of $h-md$ needs only positivity on isolated states. For any $f\in\EE_P$ choose $\epsilon>0$ so that $h-\epsilon f\in\EE_P$. The positive splitting of $hW$ forces $fW$ to be proportional to $\Xi$ by purity. As these $f$ span, local tomography gives $W=c\otimes\Xi$. Comparing $W_{PS}=c\otimes\beta$ with $\xi$ gives $c_0=c_1=c$ by independence of the $\beta_i$.

If $C_P$ is polyhedral, this unique minimizer must be independent of the interior cost $h$. Indeed, for a finite list of ray generators $p_j$, the minimum is the least of the finitely many ratios $h(p_j)/d(p_j)$ with $d(p_j)>0$. Generators killed by $d$ only increase the cost. After duplicate rays are removed, uniqueness makes the minimizing index locally constant on the connected interior.

\emph{A choice of $P$ and $d$.}
Now take $P=SA$. Write the joint effect $M$ as a finite sum of extreme ray generators $d_j$ of $\EE_{SA}$, using a compact base. In the notation of \eqref{eq:right}, the maps $Ld_j$ belong to $\Q(A,A)$ by preparing $\Xi$ and contracting with $d_j$. They sum to the identity. Applied to the first side of $\Xi$ they split a pure state. The map $T\mapsto(T\otimes\id_S)\Xi$ is injective since $L$ is onto. Hence $Ld_j$ is a nonnegative multiple of the identity for each $j$. Choose $d=d_j$ with $Ld=r\id_A$, $r>0$. Then
\[
                     d(\beta\otimes x_i)=u_A Ld(x_i)=r
                     \qquad(i=0,1).
\]
If $C_P$ were polyhedral, write $c$ for the common minimizer. Put $f_i=u_S\otimes a_i$. For $h=f_i+\epsilon u_P$ comparison with $\beta\otimes x_{1-i}/r$ gives $0\le f_i(c)\le\epsilon/r$. Letting $\epsilon$ decrease to zero gives $u_P(c)=f_0(c)+f_1(c)=0$, contrary to $d(c)=1$.

Finally take a pure state with internal marginal on $P$, using $\DE$. By \eqref{eq:faces} the closed effect cone of its auxiliary maps onto $C_P$. A linear image of a finitely generated cone is finitely generated. Hence the auxiliary effect cone has infinitely many extreme rays.
\end{proof}

\subsection{Generators from a fixed marginal}

\begin{lemma}\label{lem:generator}
For any system $A$ and any physical binary effect $a$ on $A$ there exists a linear map $X_a:V_A\to V_A$ with
\begin{equation}\label{eq:filter}
          u_A X_a=a,\qquad \exp(tX_a)\in\Q(A,A)\quad(t\in\R).
\end{equation}
\end{lemma}
\begin{proof}
Let $P$ now be the auxiliary produced by Proposition~\ref{prop:infinite}. For an internal $\alpha\in\Omega_P$, the base $B=\{d\in\EE_P:d(\alpha)=1\}$ is compact with infinitely many extreme points. We use the two-sided secants of \cite[Lemma~13]{qr1} on this effect base. Choose distinct extreme $d_i\to d_*$, all different from $d_*$. Passing to subsequences, we can arrange that
\[
 r_i=\|d_i-d_*\|,\qquad r_{i+1}/r_i\to0,\qquad
 (d_i-d_*)/r_i\to v,\qquad \|v\|=1 .
\]
Then $v(\alpha)=0$. With $d_i^+=d_{i-1}$, $d_i^-=d_{i+1}$, $s_i^+=r_{i-1}$ and $s_i^-=r_i$ we have $(d_i^\pm-d_i)/s_i^\pm\to\pm v$.

Choose $y$ with $v(y)=1$ and put $y_i=y-d_i(y)\alpha$. The $y_i$ are bounded, so one $c>0$ makes $\alpha+c y_i$ positive for all $i$. Choose a pure $\Xi_{AS}$ with internal first marginal and use $L,M,\beta$ as before. For $\beta_1=a\Xi$ and $\beta_0=\beta-\beta_1$, form
\[
             \xi_i=\alpha\otimes\beta_0+(\alpha+c y_i)\otimes\beta_1 .
\]
It is positive and $d_i\xi_i=\beta$. Lemma~\ref{lem:lift} gives $W_i$ on $PSA$ with $(W_i)_{PS}=\xi_i$ and $d_iW_i=\Xi$. Define, for $b\in V_P^*$,
\[
          T_i(b)x=(b\otimes M(x)\otimes\id_A)W_i .
\]
For $b\in\EE_P$ this is an element of $\Q(A,A)$, since $M$ contracts the $S$ wire and the open input jointly. From $LM=\id_A$ we have $T_i(d_i)=\id_A$, $M(x)(\beta)=u_A(x)$ and $M(x)(\beta_1)=a(x)$. The exact marginal in the lift gives the identity
\begin{equation}\label{eq:unit}
                 u_A T_i(b)=b(\alpha)u_A+c\,b(y_i)a .
\end{equation}

The masses of $W_i$ are bounded by their displayed marginals. Take a subsequence converging on $PSA$. Then $T_i\to T$ as linear maps from $V_P^*$ to $\operatorname{End}(V_A)$. Along this same subsequence the original neighboring points still give
\[
       \frac{T_i(d_i^\pm)-\id_A}{s_i^\pm}\longrightarrow \pm T(v),
       \qquad u_A T(v)=c a
\]
by linearity and \eqref{eq:unit}. For fixed $t>0$, raising $T_i(d_i^\pm)$ to the power $\lfloor t/s_i^\pm\rfloor$ gives limits $\exp(\pm tT(v))$. This follows by expanding the matrix logarithm at the identity. Each power lies in $\Q(A,A)$, which is closed. Take $X_a=T(v)/c$.
\end{proof}

\subsection{From generators to complex matrices}

\begin{proof}[Proof of Theorem~\ref{th:binary}]
We specify the geometric results used from \cite{qr1}. For a proper cone, transitivity of an automorphism subgroup on the dual interior by pullback is equivalent to transitivity on the primal interior \cite[Lemma~7]{qr1}. For a homogeneous, swap-invariant tensor square containing products of states and positive on products of dual rows, a transitive subgroup on the original cone lifting on one factor to square automorphisms forces that cone to be a finite direct sum of complex matrix cones \cite[Theorem~16]{qr1}.

For each $A$ put
\[
         G_A=\{g\in\mathrm{GL}(V_A):g,g^{-1}\in\Q(A,A)\}.
\]
This group preserves $C_A$ in both directions. With a basis $a_1,\ldots,a_m$ of physical effects, the derivative at zero of
\[
        (t_1,\ldots,t_m)\longmapsto
           u_A\exp(t_1X_{a_1})\cdots\exp(t_mX_{a_m})
\]
has columns $a_j$. Thus $u_AG_A$ is open in the dual interior. It is also relatively closed. If $u_Ag_n$ tends to an interior point, there exist constants $0<b<B$ with $b u_A\le u_Ag_n\le B u_A$ on $C_A$. Then $u_Ag_n^{-1}\le u_A/b$. Images of a normalized basis give bounds on the maps and their inverses. A common convergent subsequence has mutually inverse limits in $\Q(A,A)$. Connectedness now gives transitivity. Since $u_AG_A\subseteq\EE_A$, we also have $\EE_A=C_A^*$.

By the first geometric result all state cones are homogeneous, including $C_{AA}$. For arbitrary $A,B$, products of mathematical dual rows are positive on $C_{AB}$ by approximation with rescaled physical effects. For each $g\in G_A$, parallel composition gives the required action of $g\otimes\id_A$ and its inverse on this square. Local tomography and exchange supply the remaining hypotheses. The second geometric result therefore gives a direct sum.

\emph{Why a direct sum cannot remain.}
We use compact recurrence as in the proof of \cite[Lemma~8]{qr3}. For a summand let $\Pi$ be its linear projection. Choose a real linear combination $Y$ of the generators with $u_A Y=u_A\Pi$. The product formula for exponentials and closedness of $\Q$ put $\exp(tY)$ and its inverse in $G_A$. A continuous path from the identity preserves each summand, since their normalized extreme rays are the connected components of the pure-state set. On the chosen component the unit scales by $e^t$ under $\exp(tY)$, and on all others it is unchanged, by differentiation.

On the chosen summand $R(t)=e^{-t}\exp(tY)$ thus lies in the compact group of base automorphisms. Compactness follows by bounding images of a normalized basis for maps and inverses. Choose increasing integers $n_j$ with $R(n_j)$ convergent. At $t_j=n_{2j}-n_j\to\infty$, the restriction $R(t_j)$ tends to the identity. On every other summand $e^{-t_j}\exp(t_jY)$ tends to zero. Consequently $\Pi\in\Q(A,A)$. The various summand projections on the first side of a pure $\Xi_{AS}$ with internal first marginal would split it into positive terms with nonzero, disjoint first marginals. Purity permits only one summand.

\emph{Products and readouts.}
A strictly positive unit $\Tr(H\,\cdot)$ is normalized to trace by congruence with $H^{1/2}$. All systems, including composites, are now full matrix cones. Product purity, positivity of product dual rows and local tomography give simultaneous compatible product coordinates by \cite[Lemma~25]{qr1}. In these coordinates set
\[
   \ket{\Phi_d}=d^{-1/2}\sum_{j=0}^{d-1}\ket{j}\otimes\ket{j},
   \qquad \Phi_d=\ket{\Phi_d}\bra{\Phi_d}.
\]
On the second copy an effect $E$ produces $E^{\tpose}/d$ on the first. By Lemma~\ref{lem:balance} every binary decomposition can be steered, so this injective relation gives every binary measurement, in closure or physically according to the hypothesis.
\end{proof}

\section{How a bounded alphabet supplies all instruments}\label{sec:circuit}

We now work in quantum coordinates. A destructive positive operator-valued measure (POVM) $(E_i)$ on a system $B$ consumes $B$. On an input with a reference $R$ its output at label $i$ is the substate $\Tr_B[(I_R\otimes E_i)\rho_{RB}]$. In particular, specifying the effects specifies the full action of this measurement. There is no post-measurement $B$ wire.

\subsection{A small collection of readouts}

Write $X_d\ket{r}=\ket{r+1\bmod d}$ and $Z_d\ket{r}=e^{2\pi\mathrm i r/d}\ket{r}$. The $d^2$ operators $W_j=X_d^a Z_d^b$ for $j=(a,b)\in\mathbb Z_d^2$ are orthogonal in the Hilbert--Schmidt inner product. The corresponding Bell basis \cite{wernertele12} is
\begin{equation}\label{eq:bell}
          \ket{B_j}=(I\otimes\overline{W_j})\ket{\Phi_d}.
\end{equation}
The bar denotes entrywise conjugation. Let $J$ be any nontrivial generating wire and fix a two-dimensional subspace $Q$ of it with basis $\ket0,\ket1$. Each encoded qubit occupies one entire $J$ wire.

\begin{lemma}[Sufficient readouts]\label{lem:readouts}
In quantum geometry the following destructive measurements suffice for all finite quantum instruments.
\begin{enumerate}
\item On two copies of each nontrivial generator of matrix size $d$, the Bell basis measurement \eqref{eq:bell}.
\item On two copies of $J$, for each angle $t$, a four-outcome measurement whose compression to $Q\otimes Q$ is the basis measurement with vectors
\begin{equation}\label{eq:rotated}
  (D_t^*\otimes I)\ket{B_j},\qquad
  D_t=\operatorname{diag}(1,e^{\mathrm i t}),\qquad d=2 .
\end{equation}
\end{enumerate}
Physical readouts give physical instruments. Readouts in operational closure give instruments in operational closure.
\end{lemma}
\begin{proof}
\emph{Moving each input to encoded qubits.}
For an elementary $d$-level input fix an isometry $V:\C^d\to Q^{\otimes \ell}$ with $2^\ell\ge d$. Prepare the state with vector $(I\otimes V)\ket{\Phi_d}$ and measure the input together with the first half in \eqref{eq:bell}. The conditional linear operator on the input is determined by
\begin{equation}\label{eq:tele}
 (\bra{B_j}\otimes I)\bigl(\ket{x}\otimes(I\otimes V)\ket{\Phi_d}\bigr)
                  =\frac1d VW_j\ket{x}.
\end{equation}
The coefficient follows by summing the two basis indices. Every outcome has probability $1/d^2$ for normalized inputs. The preparation uses an available state and does not require an implementation of $V$ on an unknown input.

Apply this to all nontrivial input wires. Up to a known scalar each history induces a known isometry $T$ into the encoded register, including on inputs entangled with an external reference. Scalar factors of the input have unique states and can be discarded. For an arbitrary desired POVM $(E_i)$ on the original input, the conditional target on the encoded qubits can be taken to be
\begin{equation}\label{eq:compress}
      \widetilde E_i=TE_iT^*+q_i(I-TT^*)
\end{equation}
for any probability vector $(q_i)$. Indeed these effects sum to the identity on the encoded space and $T^*\widetilde E_iT=E_i$. The classical Bell label specifies which POVM to use.

\emph{Computing with recorded Pauli factors.}
Write $X=X_2$, $Z=Z_2$. We keep a classical record of a product $P$ of single-qubit Pauli operators, ignoring scalar phases. The wires carry the intended logical state conjugated by $P$. We describe the exact conditional operations, using the teleportation identities of \cite{gottesman13,cln}.

For a Hadamard or a controlled bit flip $G$ on $a=1$ or $2$ logical qubits, prepare $(I\otimes G)\ket{\Phi_2}^{\otimes a}$ with the halves regrouped. Use the $t=0$ readouts of \eqref{eq:rotated}. By \eqref{eq:tele} the conditional operator on the logical input is
\[
             2^{-a}GWP=2^{-a}(GWP G^*)G
\]
with $W$ a product of recorded Paulis. The Hadamard interchanges $X$ and $Z$. The controlled bit flip sends $X_1,Z_1,X_2,Z_2$ respectively to $X_1 X_2,Z_1,X_2,Z_1 Z_2$. Thus the left factor is again known and Pauli.

For a desired $D_t$, prepare a fresh encoded Bell pair. With readout angle $s$, the conditional operator is $W_jD_sP/2$. If $P$ is diagonal choose $s=t$. Otherwise choose $s=-t$, since $D_{-t}X=e^{-\mathrm i t}XD_t$. In both cases the logical operation is the desired phase and the new Pauli is known. Every local support stays inside $Q$, so the compression specified in the hypothesis is enough.

\emph{Why the ideal circuit can be finite.}
Every nonidentity tensor product of $I,X,\mathrm i XZ,Z$ is conjugate, up to sign, to a single $Z$ by the listed ideal gates. Local Hadamards and $D_{\pi/2}$ convert nontrivial factors to $Z$ and controlled flips reduce their product to a single factor. The phase family gives the full one-parameter group generated by $Z$ up to scalar phase. Conjugating gives the corresponding exponentials for all nonidentity Pauli products. These products form a real basis of traceless Hermitian matrices. The ordered product of their exponentials has invertible derivative at the origin in the projective unitary group. The inverse function theorem gives an identity neighborhood inside the generated subgroup. A connected group has no proper open subgroup. Thus finite products give every logical unitary up to scalar phase.

\emph{Completing the classical output.}
The encoded qubit Bell readout at $t=0$ with a second input $\ket0$ gives a computational basis readout by retaining the shift label and summing over the phase label. Recorded Pauli factors on such outputs only flip known bits. To measure \eqref{eq:compress}, append enough encoded zeros to label its outcomes and extend the isometry
\[
               x\longmapsto\sum_i\sqrt{\widetilde E_i}\,x\otimes\ket{i}
\]
to a unitary on the enlarged space with this initialization. Simulate it as above, read the label qubits, correct the classical bits and discard the rest. Paulis on discarded qubits have no effect on the reduced states. The conditional POVM on the original input is therefore $(E_i)$ for every history of the initial teleportations. The construction also acts correctly on every reference.

\emph{Returning a quantum output.}
We have obtained all finite destructive POVMs on all registers. Theorem~1 of \cite{qr5} states that in compatible complex quantum coordinates, all preparations and all such POVMs, together with routing, conditioning and discard, suffice to realize any finite instrument on the given types. Its first readout reports the branch and routing data, and its second selects a surviving output register with no pending correction. Substituting our circuits implements both readouts. The number of elementary measurements after substitution need not be two.

For the closure assertion, fix the target. Its construction has a finite tree with fixed systems at all nodes. Replace each prescribed readout by convergent physical measurements with the same labels. The resulting instrument lists converge by finite sums and compositions of linear maps, including on branches that have zero limiting probability.
\end{proof}

\paragraph{Why the output wire matters.}
Ono and Umekawa \cite[Remark~S5.37]{ono} consider a model with conditional preparations in which one can trace back a fixed output wire for each mixing seed. Here the measurement record can determine which wire survives. Rolino et al.\ \cite[Corollary~8 and Sec.~IX]{rolino} report a restriction on reversible maps in a minimal theory with conditioning. The step following their Eq.~(36) in the preprint calls for care in applying that restriction here. Knowing the type of the discarded system does not identify the factor to discard. On the input $\ket0\otimes\ket1$, keeping the first wire or the second gives different states of the same type. A permutation confined to discarded wires cannot implement this choice. Both partial traces have type $QQ\to Q$ for identical wires $Q$, so choosing between them is itself allowed by conditioning as in Definitions~6--7 of \cite{rolino}. The construction in \cite{qr5} explicitly uses conditional selection of a surviving port. With all quantum preparations, all joint POVMs and this routing rule, the restriction asserted for the quantum example is incompatible with that construction.

\subsection{Recovering the readouts from steering}

\begin{proof}[Proof of the equivalences in Theorem~\ref{th:main}]
By Lemma~\ref{lem:balance}, $\Steer_k$ gives binary steering, so Theorem~\ref{th:binary} supplies the geometry. On a system of size $r$, steering the ensemble $(E_i^{\tpose}/r)_i$ from $\Phi_r$ uniquely specifies any desired POVM $(E_i)$ with at most $k$ outcomes. Lemma~\ref{lem:balance} permits the generally unequal probabilities of these substates. The same argument applies in closure.

In these coordinates $\dim_{\R}V_A=d_A^2$ for each generator. The distinguishable pair ensures that at least one generator is nontrivial. Thus $k\ge4$ whenever the steering hypothesis holds under \eqref{eq:bound}. Each fixed Bell readout in Lemma~\ref{lem:readouts} has $d_A^2\le k$ outcomes. Extend the four projectors on $Q\otimes Q$ to a POVM on $JJ$ by adding one quarter of the complementary projection to each. This supplies the second family as well. Lemma~\ref{lem:readouts} proves sufficiency.

Conversely, in quantum geometry let $\psi_{XB}$ have retained marginal $\rho$. For any decomposition $\rho=\sum_i x_i$ use the effects
\begin{equation}\label{eq:schmidt}
              E_i=\bigl(\rho^{-1/2}x_i\rho^{-1/2}\bigr)^{\tpose}
\end{equation}
on the paired Schmidt support in $B$. The inverse is on the support of $\rho$. The effects sum to its paired support projection. Complete them on the orthogonal complement by any probability distribution. Direct Schmidt contraction gives \eqref{eq:steer}. This proves necessity for both versions.
\end{proof}

\begin{corollary}[A restriction to pure targets after classification]\label{cor:pure}
Once quantum geometry is given, under \eqref{eq:bound} it suffices to test equiprobable orthogonal pure ensembles on maximally entangled sources of Schmidt rank exactly $k$ on arbitrary supports.
\end{corollary}
\begin{proof}
For each required basis readout in Lemma~\ref{lem:readouts} the relevant subspace has dimension $r\le k$. Append a pure blank of sufficient ambient size and enlarge the embedded subspace to dimension $k$. A finite power of a nontrivial wire provides enough space. Complete the basis to this $k$-dimensional subspace and take a maximally entangled source on it and a copy. Steering the conjugate basis states, each with mass $1/k$, specifies the compression of the measurement uniquely. Supply the blank on the measured side and merge the extra outcomes, which vanish on the original subspace. This gives the required readout. The argument is continuous for fixed supports.
\end{proof}

The corollary restricts the targets only after the state spaces have been identified. The binary argument before classification used mixed substates as well.

\section{Sharpness on one indivisible wire}\label{sec:lower}

Fix $d\ge2$ and $2\le k<d^2$. Consider registers of a single elementary $d$-level wire. Allow all quantum state preparations on arbitrary registers. Besides routing whole wires and discarding, the only quantum devices are destructive POVMs with at most $k$ outcomes on any register. Close these rules under finite adaptive circuits, randomization and coarse-graining. A circuit can report more than $k$ outcomes. The restriction concerns each primitive readout, which consumes every wire it touches.

All binary effects are available, hence the theory has local tomography and satisfies $\LT$. It has exact purification on a copy. Equation~\eqref{eq:schmidt} gives every ensemble with at most $k$ terms, with arbitrary probabilities. We show that even arbitrarily accurate simulation of some channels fails.

\subsection{The first destructive use of an input}

\begin{lemma}[Overlap bound]\label{lem:overlap}
Let the unknown $d$-level input be half of $\Phi_d$. In the preceding model, condition on a positive-probability history immediately before the first primitive readout consuming this input. If that operation has $r$ outcomes, even arbitrary subsequent quantum channels to a single output wire give overlap at most $r/d^2$ with any maximally entangled target on reference and output.
\end{lemma}
\begin{proof}
All earlier records are independent of the input. Write $\Sigma$ for the normalized state of the surviving memory, averaged over this readout at the given history. The reference--memory substates $X_j$ satisfy
\begin{equation}\label{eq:forget}
             \sum_{j=1}^r X_j=\tau_d\otimes\Sigma,\qquad \tau_d=I_d/d ,
\end{equation}
because forgetting the readout discards all measured wires. Resources correlated with each other are allowed. Let $T_j$ be the channel obtained by summing all later outcomes after label $j$. For any maximally entangled projector $\Phi_U$,
\begin{align}
 \sum_j\Tr\big[\Phi_U(\id\otimes T_j)X_j\big]
 &\le\sum_j\Tr\big[\Phi_U(\tau_d\otimes T_j(\Sigma))\big]
   =\frac r{d^2} .\label{eq:overlap}
\end{align}
This is the short-message teleportation bound of \cite[Lemma~1]{cl} in the form needed here. Discarding the input counts as a single outcome.
\end{proof}

\begin{proof}[Proof of sharpness in Theorem~\ref{th:main}]
Let $U=X_d$ be the cyclic shift and $\mathcal U=\Ad_U$, where $\Ad_U(x)=UxU^*$. Its normalized Choi state $\Phi_U=(\id\otimes\mathcal U)\Phi_d$ has zero overlap with $\Phi_d$, since $\Tr U=0$. A circuit returning the input untouched thus contributes zero. An independent output contributes $1/d^2$. In every other case the first destructive use is covered by Lemma~\ref{lem:overlap}. Averaging over the preceding histories gives overlap at most $k/d^2$.

Testing the two normalized Choi states by $\Phi_U$ gives a trace distance at least $1-k/d^2$. The half diamond distance is the supremum of the output trace distance, with an arbitrary reference, so the same lower bound holds in \eqref{eq:gap}, including for limits of channels. This argument works for every traceless unitary. The one-label test is automatic, so the $k=2$ counterexample excludes it as well. Taking $d=D$ proves necessity, and \eqref{eq:bound} proves sufficiency.
\end{proof}

\paragraph{Attaining the distance bound in an enlarged model.}
The threshold already follows from the preceding circuit theory. The lower bound in \eqref{eq:gap} can be attained after adding a family of noisy channels. We make no claim of equality for the original model. On a single wire add, for each unitary $V$, the channel
\[
     \mathcal N_V=p\Ad_V+(1-p)\mathcal D,\qquad
     \mathcal D(x)=\Tr(x)\tau_d,\qquad
     p=\frac{k-1}{d^2-1},
\]
with no flag revealing the mixture. If such a device is the first operation on the input after routing, the replacement term destroys all correlation with the reference. The overlap after any continuation is at most $p+(1-p)/d^2=k/d^2$. All other first operations obey the earlier bound. Conversely $\mathcal D$ is the uniform mixture of the $d^2$ Weyl conjugations, including the identity. By convexity,
\[
        \tfrac12\|\mathcal U-\mathcal N_U\|_\diamond
        \le(1-p)(1-1/d^2)=1-k/d^2 .
\]
This proves equality in this enlarged model.

\subsection{Steering errors for longer ensembles}

The original model with destructive readouts alone also gives a quantitative separation directly in the steering task. For two lists of substates on $X$ with the same total state, let
\[
        D_{\rm lab}(x,y)=\frac12\sum_i\|x_i-y_i\|_1 .
\]
This is the largest difference of acceptance probabilities when a binary test on $X$ may depend on the label. All these tests are available. Write $e(n)$ for the supremum, over pure sources and equiprobable $n$-term ensembles of their first marginals, of the infimum of $D_{\rm lab}$ over measured ensembles with the same label set.

\begin{proposition}[Amplification on a fixed elementary type]\label{prop:bell}
In the original model put $q=d^2$. Then
\begin{equation}\label{eq:error}
      e(n)=\max\{0,1-k/n\}\quad(1\le n\le q),\qquad
      \lim_{n\to\infty}e(n)=1 .
\end{equation}
For $n\ge2$ the lower bound $e(n)\ge 1-k^{\lceil\log_q n\rceil}/n$ holds.
\end{proposition}
\newpage
\begin{proof}
The subset construction and the discrimination ratio for a single measurement have a precedent in Shi and Tang \cite[Proposition~1]{shi}. Here a circuit may produce an unrestricted number of final records. The issue is whether a joint adaptive strategy can beat the discrimination bound. A different string obstruction for nonquantum state spaces appears in \cite[Sec.~6]{qr4}.

For $n>k$ start with the ideal POVM $(E_i)$ from \eqref{eq:schmidt}. Choose a uniform $k$-element subset $S$ of the labels. Use the physical measurement on those labels with effects
\[
               E_i+\frac1k\sum_{\ell\notin S}E_\ell,\qquad i\in S .
\]
The resulting substate at each label dominates $(k/n)x_i$. The residuals have total mass $1-k/n$, giving $e(n)\le1-k/n$. For $n\le k$ exact steering is available.

For the converse consider $m$ independent Bell pairs, each prepared in a uniformly random member of \eqref{eq:bell}. Let $P_m$ be the optimal probability of identifying the entire string of Bell labels, allowing arbitrary independent resources. We claim that
\begin{equation}\label{eq:string}
                       P_m=(k/q)^m .
\end{equation}
For one pair, partition its basis into $k$ nonempty groups and guess one representative of each group after the corresponding projective readout. Independent repetitions attain the right side.

Set $P_0=1$ and argue by induction for the upper bound. Condition on the history before the first operation consuming any of the given wires. Suppose it touches $h\ge1$ distinct pairs. Write $a$ for the labels on those pairs and $b$ for the remaining labels. Conditional on $a,b$, let $\sigma_j^{a,b}$ be the subnormalized residual state at outcome $j$, including untouched wires and the remaining memory. Forgetting the readout leaves
\[
             \sum_j\sigma_j^{a,b}=\omega\otimes\Phi_b ,
\]
where $\Phi_b$ denotes the product of the untouched Bell projectors. The state $\omega$ is independent of all labels because a single surviving half of a touched pair is maximally mixed. For a continuation after $j$, let $F^j_{a,b}$ be its effect for guessing $(a,b)$. Since $\sigma_j^{a,b}\le\omega\otimes\Phi_b$, the contribution from this outcome is bounded by
\[
 \frac1{q^m}\sum_{a,b}\Tr(F^j_{a,b}\sigma_j^{a,b})
 \le \frac1{q^h}\,\frac1{q^{m-h}}\sum_b
 \Tr\!\left[\left(\sum_a F^j_{a,b}\right)(\omega\otimes\Phi_b)\right]
 \le q^{-h}P_{m-h}.
\]
The last strategy simply forgets its guess for $a$ and uses an independently prepared $\omega$. The sum over at most $k$ outcomes is at most $kq^{-h}(k/q)^{m-h}\le(k/q)^m$. A history using no input wire guesses with probability $q^{-m}$. This proves \eqref{eq:string} even for joint adaptive readouts.

For $m=\lceil\log_q n\rceil$ choose $n$ distinct strings with vectors $\ket{B_i}$ from this full list. Use the pure source $n^{-1/2}\sum_{i=1}^n\ket i_X\ket{B_i}$, taking enough wires on $X$ for orthonormal flags. Prescribe the substates $\ket i\bra i/n$ on $X$. A binary test of the reported flag has ideal score one. Its measured score is the probability of identifying a uniformly random string in the chosen subset. Running the same decoder on the full list gives at least $n/q^m$ times this score, so the score is at most $k^m/n$ by \eqref{eq:string}. This proves the stated lower bound, gives equality in \eqref{eq:error} for $k<n\le q$, and gives the limit since $k^m/n\le k n^{\log_q k-1}\to0$.
\end{proof}

\newpage
\section{Why the choice of purification matters}\label{sec:selected}

The steering test in Theorem~\ref{th:main} ranges over all pure sources. Consider choosing one purification for each full-rank retained state and testing all ensembles from it. Even testing every cut of the retained register leaves a gap for exact implementation.

In the example of \cite[Appendix~G]{nakahira} a separate primitive type of the appropriate size can purify a composite register, with unrestricted readouts on that primitive type. Here one type generates all registers. The auxiliary has an extra wire, in contrast to the two equal copies in \cite[Supplement S3]{surace}.

\begin{theorem}[Selected purifications on a single wire type]\label{th:selected}
For each $d\ge2$ there is a theory on finite registers generated by one elementary $d$-level wire with the following properties.
\begin{enumerate}
 \item It has quantum geometry, all states and exact purification on a copy. Every POVM with at most $d^2-1$ outcomes and every finite POVM with positive definite effects is physical. All finite quantum instruments are in operational closure.
 \item For each register $R$ of $m$ wires and each full-rank state of $R$, a pure extension $\Theta_{RF}$ can be chosen using $m+1$ auxiliary wires. For every source in this selected family and each wire cut $R=XB$, every finite ensemble of $\Theta_X$ can be steered exactly by measuring $BF$.
 \item The only physical unitary channel on the elementary wire is the identity.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{A subspace for the auxiliary.}
Allow all quantum states, routing, discarding and all destructive measurements specified in part~1. We add the destructive measurements below and close the rules under finite adaptive circuits with classical control. All binary quantum effects are present. Product tests separate states and $\LT$ holds.

On the $m+1$ auxiliary wires take
\begin{equation}\label{eq:code}
 K=\lin\{\ket{j_1,\ldots,j_{m+1}}:
                  j_1+\cdots+j_{m+1}=0\pmod d\}.
\end{equation}
There are $d^m$ basis strings. Purify each full-rank state of $R$ using $K$ as the exact Schmidt support in $F$. In the computational basis for any cut $R=XB$, write this purification as
\[
          \ket{\Theta}=\sum_{x,b}\ket{x}_X\ket{b}_B\ket{v_{xb}}_F .
\]
The vectors $v_{xb}\in K$ are linearly independent since their Gram matrix, up to transpose, is the full-rank state on $R$.

Let $S=\supp\Theta_{BF}$ denote the support of the reduced density matrix and $\Pi_S$ its projection. For every finite POVM $(D_i)_{i=1}^r$ on $S$, extend its effects by zero on $S^\perp$ and add the physical measurement on $BF$ given by
\begin{equation}\label{eq:protected}
             E_i=D_i+\frac1r(I-\Pi_S),\qquad 1\le i\le r .
\end{equation}
Do this for all the selected states and all cuts, including trivial $B$. The additional term vanishes on the chosen support, so \eqref{eq:schmidt} proves part~2.

Mixing a POVM with a uniform coin of arbitrarily small positive weight gives positive definite effects approaching the original list. The two-readout realization of \cite[Theorem~1]{qr5} therefore gives all finite instruments in operational closure by continuity. Even the cone generated by actual events contains every completely positive map. For a nonzero such map prepare its Choi operator divided by its trace and contract its reference half with the input by a binary Bell projection. The successful branch is a positive multiple of the map, with no prescribed weight.

\emph{The restriction on one unknown wire.}
For any one wire $Q$ of a register measured by \eqref{eq:protected} write $BF=QL$ and form the slices
\begin{equation}\label{eq:slice}
       K_i^Q=(\bra i_Q\otimes I_L)S,\qquad 0\le i<d .
\end{equation}
We claim that $K_i^Q\cap K_j^Q=\{0\}$ for $i\ne j$. If $Q$ is in $F$, the sum of the other auxiliary digits is $-i$ modulo $d$ in the $i$th slice. These spaces are orthogonal for different $i$. If $Q$ is in $B$, write $b=(i,b')$ after reordering. The support $S$ is spanned by the vectors $\sum_b\ket b\ket{v_{xb}}$ indexed by $x$. Its $i$th slice lies in the remaining $B$ space tensored with
$\lin\{v_{x,(i,b')}:x,b'\}$. These latter spans have zero intersection for different $i$ by linear independence. Orthogonality is unnecessary.

Suppose this measurement is the first one to consume the unknown wire $Q$. Condition on a positive-probability history up to that point. Let $\gamma_{LM}$ be the joint state of the remaining measured wires and unmeasured memory. It is independent of the unknown input. Its marginal $\gamma_L$ cannot be supported in all the subspaces \eqref{eq:slice}. Choose $i$ and a unit vector $w\perp K_i^Q$ with $\bra w\gamma_L\ket w>0$. Then $\ket i\ket w\in S^\perp$. Each effect of \eqref{eq:protected} dominates the product operator $r^{-1}\ket i\bra i\otimes\ket w\bra w$.

Feed half of $\Phi_d$ into the input. At each label the reference--memory substate therefore dominates
\begin{equation}\label{eq:product}
       \frac{1}{dr}\ket i\bra i_{\rm ref}
                    \otimes {}_L\!\bra w\gamma_{LM}\ket w_L .
\end{equation}
This nonzero product operator is used only as a positive lower bound. The continuation summed over all later outcomes is a channel on the memory. It preserves the trace of this positive term and cannot create entanglement with the reference. A rank-one maximally entangled Choi state cannot dominate a nonzero separable operator, since domination implies inclusion of supports. Positive definite effects give the same obstruction by domination of a small positive multiple of a product projector.

For all other primitive measurements Lemma~\ref{lem:overlap} bounds the conditional overlap by $(d^2-1)/d^2<1$, even with unrestricted continuations. This includes discarding. The only route left for a unitary is to return the untouched input. Indeed earlier histories are independent of the input, and a convex combination can equal a pure Choi state only if each positive-weight contribution has that same normalized state. This proves part~3.
\end{proof}

For $d=2$ the subspace in \eqref{eq:code} is the even-parity subspace. The selected sources steer ensembles of arbitrary size, while every pure source steers up to three labels. No nonidentity one-qubit unitary is physical. Yet every such unitary can be approximated arbitrarily closely.

\paragraph{Why one extra wire is needed.}
In this single-type setting, for each $m\ge2$ the auxiliary size $m+1$ is minimal for the separation in Theorem~\ref{th:selected}. Full rank forces at least $m$ auxiliary wires by Schmidt rank. With exactly $m$, steering every ensemble for even one such source fixes every POVM on its auxiliary. Indeed the Schmidt contraction in \eqref{eq:schmidt} is bijective on the full spaces, so applying the steering hypothesis to the ensemble induced by any mathematical POVM realizes that POVM. Supplying blanks on $m-2$ wires then gives every two-wire readout, hence every instrument by Lemma~\ref{lem:readouts}.

\newpage
\paragraph{What the selected family forces in closure.}
In quantum geometry, the steering property in part~2 alone already gives all finite instruments in closure. For any register $B$ of size $r$ take a copy $X$ and choose the selected purification of
\[
           \rho_\epsilon=(1-\epsilon)\Phi_r+\epsilon I_{XB}/r^2
           \qquad (0<\epsilon<1)
\]
on $R=XB$ and $F$. Projecting its vector onto the $\Phi_r$ component and normalizing gives a product $\ket{\Phi_r}\otimes\ket{\beta_\epsilon}_F$ at trace distance $\sqrt{1-\Tr(\Phi_r\rho_\epsilon)}\le\sqrt{\epsilon}$ from the source. This is a comparison of states, requiring no physical projection. The $X$ marginal is $I/r$ for both states. For a desired POVM $(E_i)$ on $B$, steer $(E_i^{\tpose}/r)$ from the selected source by a measurement on $BF$. Supplying $\beta_\epsilon$ locally instead produces a POVM $(E_i^\epsilon)$ on $B$. Contractivity under the measurement with its classical record gives
\[
             \frac1{2r}\sum_i\|E_i^\epsilon-E_i\|_1
             \le\sqrt{\epsilon}.
\]
Thus every POVM is in operational closure. The finite construction of \cite{qr5} passes to that closure as in Lemma~\ref{lem:readouts}.

\paragraph{What changes at a pure retained state.}
If the selected marginals also covered every pure state on each $R=XB$, an extension of such a state would have to be $\psi_{XB}\otimes\beta_F$. Supplying $\beta_F$ locally would then transfer the exact measurement on $BF$ to a measurement on $B$. An arbitrarily close full-rank retained marginal need not allow this substitution.

\section{Conclusion}

The steering alphabet has two distinct roles. Two equiprobable terms force the state geometry because a binary split can be lifted without disturbing the parent marginal. A larger alphabet allows a Bell readout on each elementary input. Once those readouts and a single family of encoded qubit measurements are available, the size of the final instrument imposes no further label requirement on the original steering tests.

The threshold depends on the physical factorization into wires. In the restricted circuit theory the first operation consuming an indivisible input has only $k$ possible records with which to preserve its correlations. The resulting obstruction survives arbitrary later processing. The quantifier over sources matters separately. In quantum geometry, selecting a purification for every full-rank state and testing every cut with all ensemble sizes guarantees arbitrary accuracy. One additional auxiliary wire beyond the minimum Schmidt size already permits exact dynamics to fail. The threshold theorem avoids this gap by testing every pure source, with just one prescribed alphabet size.

\end{document}